\documentclass[11pt,letterpaper]{article}

\usepackage[margin=0.95in,top=0.94in,bottom=0.90in,headheight=14pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs,caption,pgfplots}
\usepackage{microtype,fancyhdr,xcolor}
\usepackage{tocloft}
\usepackage{hyperref}

\definecolor{denim}{HTML}{1560BD}
\definecolor{ink}{HTML}{233C4A}
\definecolor{measured}{HTML}{006A78}
\definecolor{prediction}{HTML}{AF501D}
\hypersetup{pdftitle={Schwarzschild Ray Tracing: Numerical Validation of Photon Orbits Near the Capture Threshold},pdfauthor={Aaditya Bhaumik Sahu},
  pdfsubject={Spatial photon orbits, numerical tests, and an interactive ray tracer},
  pdfkeywords={Schwarzschild geometry, gravitational lensing, ray tracing, Runge-Kutta methods, numerical validation},
  colorlinks=true,allcolors=denim,linktoc=all,bookmarksnumbered=true,
  pdfdisplaydoctitle=true,pdfstartview=FitH}
\pgfplotsset{compat=1.18}
\pgfplotsset{paperaxis/.style={
  font=\small,tick label style={font=\footnotesize},label style={font=\small},
  axis line style={draw=ink!70},tick style={draw=ink!70},
  grid=major,grid style={gray!20},tick align=outside,
  legend style={font=\footnotesize,draw=none,fill=white,inner sep=3pt},
  legend cell align=left,scaled ticks=false}}
\graphicspath{{figures/}}
\newcommand{\rs}{r_{\mathrm{s}}}
\newcommand{\bc}{b_{\mathrm{c}}}
\newcommand{\xvec}{\mathbf{x}}
\newcommand{\vvec}{\mathbf{v}}
\newcommand{\Co}{\mathcal{C}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\er}{\mathbf{e}_r}
\newcommand{\ephi}{\mathbf{e}_\phi}

\newcommand*{\AuthorEmail}{aadityasahu26@gmail.com}
\newcommand{\AuthorName}{Aaditya Bhaumik Sahu}
\newcommand{\School}{Syosset High School, Syosset, New York, USA}
\newcommand{\MathCircle}{AMMOC -- An International Math Circle}
\newcommand{\EmailLine}{
  \ifx\AuthorEmail\empty
    \textit{[Email address to be supplied]}
  \else
    \href{mailto:\AuthorEmail}{\expandafter\nolinkurl\expandafter{\AuthorEmail}}
  \fi
}
\title{Schwarzschild Ray Tracing: Numerical Validation of Photon Orbits Near the Capture Threshold}
\author{\AuthorName}
\date{December 2026}

\makeatletter
\renewcommand{\@maketitle}{
  \begingroup
  \centering
  {\LARGE\bfseries \@title\par}
  \vspace{9pt}
  {\large \@author\par}
  \vspace{3pt}
  {\small \School\par
  \MathCircle\par
  \EmailLine\par}

  \renewcommand{\thefootnote}{}
  \renewcommand{\@makefntext}[1]{\noindent##1}
  \footnotetext{
    \textit{2020 Mathematics Subject Classification.}
    Primary 65L06. Secondary 83C57, 83-08, 65L20.\\
    \textit{Keywords.} Schwarzschild geometry, ray tracing,
    gravitational lensing, Runge--Kutta methods.\\
    \textit{Date.} \@date.
  }
  \endgroup
}
\makeatother
\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{1.5em}
\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
I built an interactive, browser-based ray tracer to see how light from the far side of a thin accretion disk bends around a Schwarzschild black hole. For each pixel, I trace a ray backward on the GPU using the fourth-order Runge--Kutta method. How accurately can I follow a ray that comes close to being captured? I used a separate double-precision CPU integrator to check the capture threshold and deflection angles. On the CPU the relative difference from the predicted threshold was about $10^{-13}$, and the measured convergence order for one scattering orbit was $3.982$. The estimated second-order weak-field deflection coefficient differed from the theoretical value of $15\pi/4$ by approximately $0.0069\%$. The GPU and a finer CPU calculation agreed on the outcomes of all 14 launches I tested near the threshold. For one escaping ray, however, the outgoing angles differed by $0.065^\circ$. Knowing that a ray escapes still leaves open how accurately I have traced its path. The renderer also includes diagnostic views of numerical drift in conserved quantities. These results establish agreement in specific numerical tests rather than the accuracy of every rendered ray. The model is restricted to Schwarzschild spatial trajectories, uses simplified camera and disk emission models, and does not perform full relativistic radiative transfer. 

The followings are the relevant supportive materials:
\begin{itemize}
    \item \textbf{Interactive simulator:}
\href{https://black-hole-raytracer.vercel.app}
{black-hole-raytracer.vercel.app}
\item \textbf{Source code and data:}
\href{https://github.com/MindqueBlast/black-hole-raytracer}
{github.com/MindqueBlast/black-hole-raytracer}
\end{itemize}
\end{abstract}
\vspace{1em}

\pdfbookmark[1]{Table of Contents}{toc}
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}
\label{sec:intro}
One of the things I find interesting about black holes is that we can see parts of the accretion disk that would normally be hidden behind them. In Fig.~\ref{fig:render}, the entire disk lies in one plane. How does some of its light reach us from above and below the dark region?

\begin{figure}[!htb]
\centering
\includegraphics[width=0.86\textwidth,trim=0bp 43bp 0bp 37bp,clip]{F1-annotated.png}
\caption{I placed the camera nine Schwarzschild radii from the center, $32^\circ$ above the disk plane. The disk extends from $3\rs$ to $7.5\rs$, where $\rs$ is the Schwarzschild radius. Notice the narrow arc above the shadow. Color and exposure are for visualization.}
\label{fig:render}
\end{figure}

In 1979, Jean-Pierre Luminet calculated how a black hole surrounded by a thin disk would look \cite[Fig.~11]{luminet}. Ray tracing has since been used to make the images in \textit{Interstellar} \cite{james} and to compare models of the black hole in M87 with observations by the Event Horizon Telescope \cite[Sec.~6]{eht}.

I started this project because I wanted to calculate the paths of the photons myself. In my browser application, I can change the mass of the black hole, move the camera, and change the inner and outer radii of the disk. I can then follow rays from the camera and check where they cross the disk plane.

How could I tell whether the paths were accurate? Two calculations could agree that a ray escapes and still send it in different directions. I used an established Cartesian form of the orbit equation to build the renderer. I then tested the capture threshold and the bending angles separately, and compared individual GPU rays with a finer CPU calculation.

\section{From a photon orbit to a Cartesian equation}
\label{sec:math}
\subsection{The orbit in its own plane}
I use units in which $G=c=1$, so a black hole of mass $M>0$ has Schwarzschild radius $\rs=2M$. Write $f(r)=1-2M/r$. Outside the horizon the Schwarzschild metric is
\begin{equation}
 \dd s^2=-f(r)\,\dd t^2+\frac{\dd r^2}{f(r)}
           +r^2(\dd\theta^2+\sin^2\theta\,\dd\phi^2).
 \label{eq:metric}
\end{equation}
By spherical symmetry, I can choose coordinates for each ray so that its motion lies in the plane $\theta=\pi/2$. This plane can change from pixel to pixel. The disk has to stay in the same plane for all the rays.

Let $\lambda$ be an affine parameter along the photon path, and write $r_\lambda=\dd r/\dd\lambda$, with the same convention for $t$ and $\phi$. The geodesic Lagrangian in the ray's plane is
\[
  \mathcal L=\tfrac12\bigl(-f t_\lambda^2+r_\lambda^2/f+r^2\phi_\lambda^2\bigr).
\]
Since $t$ and $\phi$ do not appear explicitly, the energy $E=f t_\lambda$ and signed angular momentum $L=r^2\phi_\lambda$ are constant. I take $E>0$ for the future-directed photon. The null condition $\mathcal L=0$ gives
\begin{equation}
 r_\lambda^2=E^2-f(r)\frac{L^2}{r^2}.
 \label{eq:radial}
\end{equation}

At the turning point of a scattering ray, $r_\lambda$ vanishes. To avoid dividing by it there, I use the radial Euler--Lagrange equation. With $f_r=\dd f/\dd r$, it gives
\begin{align*}
 r_{\lambda\lambda}
 &= -\tfrac12 f f_r t_\lambda^2+\frac{f_r}{2f}r_\lambda^2+fr\phi_\lambda^2\\
 &= -\frac{f_r L^2}{2r^2}+\frac{fL^2}{r^3}
  =\frac{L^2}{r^3}\left(1-\frac{3M}{r}\right).
\end{align*}
Here the two terms containing $E^2$ cancel by Eq.~\eqref{eq:radial}. In particular, this calculation also applies to a circular orbit.

For $L\ne0$, let $u=1/r$ and $b=|L|/E$. The impact parameter $b$ is the perpendicular distance from the center to the incoming asymptote of a ray from infinity. It generally differs from the distance of closest approach. With primes denoting derivatives with respect to $\phi$, we have $r_\lambda=-Lu'$ and $r_{\lambda\lambda}=-L^2u^2u''$. The two radial equations become
\begin{equation}
 (u')^2+u^2-2Mu^3=\frac{1}{b^2},\qquad
 u''+u=3Mu^2.
 \label{eq:binet}
\end{equation}

\subsection{Where does the fifth power of the radius come from?}
\label{sec:cartesian}
For the disk intersection I want a position $\xvec$ in a common three-dimensional coordinate system. I set $|\xvec|$ equal to the Schwarzschild radial coordinate $r$ and use the angles to specify the direction of $\xvec$. Which Cartesian acceleration will trace the orbit in Eq.~\eqref{eq:binet}?

I can rescale the affine parameter by a constant and orient the angle in the ray's plane so that $r^2\dot\phi=h>0$ is constant. Here a dot denotes a derivative with respect to the integration parameter $\sigma$. This choice makes the transverse acceleration $(1/r)\,\dd(r^2\dot\phi)/\dd\sigma$ vanish. For the radial component I need $\dot r$ and $\ddot r$. Since $\dot\phi=hu^2$,
\[
 \dot r=-\frac{u'}{u^2}\dot\phi=-hu',\qquad
 \ddot r=-h^2u^2u''.
\]
The radial component contains the same combination $u''+u$ as the orbit equation. In fact,
\[
 a_r=\ddot r-r\dot\phi^2=-h^2u^2(u''+u)
     =-3Mh^2u^4=-\frac{3Mh^2}{r^4}.
\]
How does the fourth power become a fifth power? The radial component multiplies the \emph{unit} vector $\er=\xvec/r$. This gives the equation I use in the renderer,
\begin{equation}
 \boxed{\ddot{\xvec}=-\frac{3Mh^2}{r^5}\xvec}.
 \label{eq:cartesian}
\end{equation}
Walters and Forbes obtained this equation in the Schwarzschild limit of their Kerr formulation \cite[Eqs.~(12)--(13)]{walters}. Their $L^2+Q$ corresponds to $h^2=|\xvec\times\dot{\xvec}|^2$ here.

To check the reverse direction, put $\vvec=\dot{\xvec}$. Equation~\eqref{eq:cartesian} gives
\[
 \frac{\dd}{\dd\sigma}(\xvec\times\vvec)=\xvec\times\ddot{\xvec}=0.
\]
For $h>0$ this fixes the plane and keeps $r^2\dot\phi=h$ in the chosen orientation. The radial calculation then runs backward and gives the second equation in \eqref{eq:binet}. For a radial ray, $h=0$ and $\ddot{\xvec}=0$, in agreement with $L=0$ and $r_{\lambda\lambda}=0$ above. With matching initial data this gives the Schwarzschild spatial path even for strong bending. The parameter $\sigma$ does not give the photon's arrival time.

\subsection{Which ray have I launched?}
\label{sec:launch}
I also need the first equation in \eqref{eq:binet}. It tells me how to specify an impact parameter when a numerical ray starts a finite distance from the black hole. Define
\begin{equation}
 \Co=\tfrac12|\vvec|^2-\frac{Mh^2}{r^3}.
 \label{eq:invariant}
\end{equation}
Since $h$ is constant and $\xvec\cdot\vvec=r\dot r$, Eq.~\eqref{eq:cartesian} gives
\[
 \dot{\Co}=\vvec\cdot\ddot{\xvec}+\frac{3Mh^2\dot r}{r^4}
          =-\frac{3Mh^2\dot r}{r^4}+\frac{3Mh^2\dot r}{r^4}=0.
\]
For $h>0$, the squared speed is $\dot r^2+r^2\dot\phi^2=h^2[(u')^2+u^2]$. It follows that
\begin{equation}
 \frac{2\Co}{h^2}=(u')^2+u^2-2Mu^3=\frac{1}{b^2},
 \qquad b=\frac{h}{\sqrt{2\Co}}\quad(\Co>0).
 \label{eq:impact}
\end{equation}
I can therefore calculate $b$ at launch, even for an incoming ray that will be captured. A radial ray of nonzero speed has $b=0$.

\subsection{The boundary between capture and escape}
\label{sec:threshold}
For an incoming ray from infinity, Eq.~\eqref{eq:radial} reads $r_\lambda^2/E^2=1-b^2V(r)$, where
\[
 V(r)=\frac{1-2M/r}{r^2},\qquad
 \frac{\dd V}{\dd r}=\frac{2(3M-r)}{r^4}.
\]
A ray can turn around only where $b^2V(r)=1$. The maximum of $V$ outside the horizon is $V(3M)=1/(27M^2)$, so the critical impact parameter is
\begin{equation}
 \bc=3\sqrt{3}M=\frac{3\sqrt{3}}{2}\rs.
 \label{eq:critical}
\end{equation}
If $b<\bc$, there is no turning point and the ray is captured. If $b>\bc$, the ray reaches a turning point outside $3M$, where $r_{\lambda\lambda}>0$, and escapes.

What happens at equality? For $b=\bc$ the radial equation factors as
\[
 \frac{r_\lambda^2}{E^2}=\frac{(r-3M)^2(r+6M)}{r^3}.
\]
Just outside $3M$, the inward radial speed is proportional to $r-3M$ to leading order. The integral of $\dd r/(r-3M)$ diverges there, so a ray coming from infinity approaches $3M$ asymptotically. A ray already at $3M$ with zero radial velocity can remain on a circular orbit. These circular photon orbits make up the photon sphere.

\section{Tracing a ray from a pixel to the disk}
\label{sec:implementation}
\subsection{Running the calculation in a browser}
If I started at the disk, I would have to follow many photons that never reach the camera. Instead, for each pixel I start at the camera and trace a ray backward. Reversing $\vvec$ leaves $|\xvec\times\vvec|^2$ unchanged, so reversing the parameter in Eq.~\eqref{eq:cartesian} traces the same curve in the opposite direction.

I built the application with JavaScript, Three.js, and GLSL. JavaScript passes the camera position, mass, and disk settings to a fragment shader. The shader constructs a direction from the pixel's screen coordinates and the camera's orientation. Since one pixel does not depend on the next, the GPU can trace many rays in parallel.

For each ray I store $h_0=|\xvec_0\times\vvec_0|$ at launch. The conservation calculation in Section~\ref{sec:cartesian} lets me use this value throughout the integration. I apply the fourth-order Runge--Kutta method (RK4) to the system
\begin{equation}
 \dot{\xvec}=\vvec,\qquad
 \dot{\vvec}=-\frac{3Mh_0^2}{r^5}\xvec.
 \label{eq:system}
\end{equation}
I use smaller steps near the black hole, where the ray can change direction quickly. With the horizon enabled, the step rule in the shader is
\[
 \Delta\sigma=\operatorname{clamp}\bigl(0.075(r-0.95\rs),\,0.012M,\,0.25M\bigr).
\]
Here $\operatorname{clamp}(s,a,b)=\min(b,\max(a,s))$. I limit the calculation to 400 steps per ray to keep the image interactive. I use a different step rule for the CPU tests in Section~\ref{sec:finite}.
JavaScript also handles the interface and passes these parameters through shader uniforms.
\subsection{Disk crossings and stopping conditions}
The disk lies in the plane $y=0$. Suppose that $y$ changes sign during a step. I want the point on the segment from $\xvec_n$ to $\xvec_{n+1}$ whose $y$ coordinate is zero. Solving $y_n+s(y_{n+1}-y_n)=0$ gives
\begin{equation}
 s=\frac{-y_n}{y_{n+1}-y_n},\qquad
 \xvec_{\mathrm{hit}}=\xvec_n+s(\xvec_{n+1}-\xvec_n).
 \label{eq:hit}
\end{equation}
If $|\xvec_{\mathrm{hit}}|$ lies between the disk radii, the shader adds light to the pixel. A ray can cross the disk more than once. After each contribution I reduce the fraction of light that can still reach the camera from farther along the ray. Equation~\eqref{eq:hit} uses a straight segment to approximate a curved path, so the accuracy of a disk crossing is a separate question from the accuracy of an RK4 endpoint.

I classify a ray as \emph{captured} when it crosses the horizon and as \emph{escaped} when it reaches the escape radius moving outward. A ray that runs out of steps before either event is \emph{exhausted}. Only escaped rays sample the procedurally generated background starfield. I keep the other two outcomes separate because reaching the step limit tells me when the program stopped, but leaves open what would have happened to the photon.

\subsection{How I assign brightness and color}
\label{sec:light}
I set the minimum inner radius of the disk to $6M=3\rs$, the radius of the innermost stable circular orbit (ISCO) for matter around a Schwarzschild black hole \cite{page}. This is twice the radius of the circular photon orbit.

With Doppler shifting enabled I treat the emitting matter as moving in circular orbits. I take the positive sense about the disk axis to be the direction of rotation of the matter, with angular velocity $\Omega=\sqrt{M/r^3}$. For the photon traveling from the disk to the observer, let $L_y$ be its signed angular momentum about this axis. The ratio $\lambda_y=L_y/E$ retains the sign that is lost in $b$. For a static observer at infinity the frequency ratio is \cite[Eqs.~(16)--(19)]{luminet}
\begin{equation}
 g=\frac{\nu_{\mathrm{obs}}}{\nu_{\mathrm{emit}}}
  =\frac{\sqrt{1-3M/r}}{1-\Omega\lambda_y}.
 \label{eq:frequency}
\end{equation}
At the same radius the numerator is the same on both sides of the disk. The denominator changes with the direction of the photon. This helps explain why the two sides can differ in brightness even at the same emission temperature.

I use $T_{\mathrm{obs}}=gT_{\mathrm{emit}}$, weight the emission by $T_{\mathrm{obs}}^4$, and approximate the color with a blackbody color function. The camera in Fig.~\ref{fig:render} is at a finite radius. I use Euclidean launch directions there and the distant-observer factor in Eq.~\eqref{eq:frequency}. The image therefore illustrates the shifts without predicting the spectrum measured by that particular camera.

\section{Testing the calculated paths}
\label{sec:tests}
Does the calculation put the boundary between capture and escape in the right place? A ray might still bend through the wrong angle on its way out. To check that, I also measured the deflection and how it changed when I took smaller steps.

I used a separate double-precision (Float64) CPU integrator for the straight-line (T1), deflection (T2), capture (T3), and convergence (T5) tests. T4 measures changes in the conserved quantities on the GPU. These labels match the project files. Except for the zero-force test, I use $M=0.5$, so $\rs=1$ in the numerical units below.

\subsection{Starting and ending a ray at finite radii}
\label{sec:finite}
The theoretical deflection angle is measured between asymptotes. In the tests I start at $(-D,b)$ with $D,b>0$ and $r_0=\sqrt{D^2+b^2}>3M$. Why not launch the ray horizontally to the right at unit speed? The signed planar angular momentum would be $-b$, as desired, but Eq.~\eqref{eq:invariant} would give
\[
 \Co=\frac12-\frac{Mb^2}{r_0^3}.
\]
By Eq.~\eqref{eq:impact} the asymptotic impact parameter would then differ from the $b$ I was trying to test.

Instead, I prescribe the signed angular momentum $-b$ and $\Co=1/2$. In the usual counterclockwise polar basis the tangential velocity is $-b/r_0$. Subtracting its square from the required squared speed gives the radial velocity up to sign. Taking the incoming sign yields
\[
 \vvec_0=-\sqrt{1-\frac{b^2}{r_0^2}+\frac{2Mb^2}{r_0^3}}\,\er
          -\frac{b}{r_0}\,\ephi .
\]
The first two terms under the square root add to $D^2/r_0^2>0$. This initialization specifies $b$ without requiring the ray to escape.

With $r$ and $b$ in units of $\rs$, my CPU step rule for a given scale $\epsilon$ is
\begin{equation}
 \Delta\sigma=\min\!\left(\epsilon\max\!\left(1,(r/3)^{3/2}\right),
                              \max(1,b/2)\right).
 \label{eq:step}
\end{equation}
For a scattering ray I add up the angular sweep $\Phi$ between the two numerical endpoints, keeping complete revolutions. This leaves out the sweep between each endpoint and infinity. On either outer branch Eq.~\eqref{eq:binet} gives $|\dd\phi|=|\dd u|/\sqrt{b^{-2}-u^2+2Mu^3}$. If $r_1$ is the final radius, the corrected angle is
\begin{equation}
 \alpha=\Phi+\sum_{i=0}^{1}\int_0^{1/r_i}
          \frac{\dd u}{\sqrt{b^{-2}-u^2+2Mu^3}}-\pi .
 \label{eq:deflection}
\end{equation}
The subtraction removes the angular sweep of a straight line from infinity to infinity.

\subsection{Which rays are captured?}
\label{sec:capture}
In T1 I set the force to zero. For $b=3,10,40,160$ in a fixed length unit, the maximum transverse deviation from a straight line was zero. This checks the simplest limit of the calculation. A program that always drew straight lines would pass it too.

For T3 I bisected the interval $[2,3.5]\rs$, keeping one captured ray and one escaped ray as the endpoints. I used $D=10^5$ and $\epsilon=3\times10^{-4}$. Figure~\ref{fig:capture} shows how the two outcomes approach the predicted boundary. After 51 bisections I could no longer represent a distinct midpoint in double precision. The last captured and escaped values of $b/\rs$ were
\[
 2.5980762113535762\quad\text{and}\quad 2.5980762113535767.
\]
Using the captured endpoint as $b_{\mathrm{num}}/\rs$ gives
\[
 \frac{|b_{\mathrm{num}}-\bc|}{\bc}\simeq 1.00\times10^{-13}.
\]
The endpoints were about $4.44\times10^{-16}\rs$ apart in double precision, yet $|b_{\mathrm{num}}-\bc|$ was about $2.60\times10^{-13}\rs$. Bisection locates the change in the \emph{numerical} outcome. The bracket width gives no bound on the integration error. Varying $D$ and $\epsilon$ gave relative differences from $4.2\times10^{-14}$ to $1.0\times10^{-13}$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}
\begin{axis}[paperaxis,width=.82\textwidth,height=1.62in,xlabel={$b/\rs$},
 xmin=1.95,xmax=3.55,ymin=-.32,ymax=1.32,xtick={2,2.25,2.5,2.75,3,3.25,3.5},
 ytick={0,1},yticklabels={Captured,Escaped},minor tick num=0]
\addplot[prediction,dashed,thick] coordinates {(2.598076211353316,-.32) (2.598076211353316,1.32)};
\addplot[only marks,mark=*,mark size=1.65pt,measured] table[x=b,y=outcome] {figures/capture.tex};
\node[anchor=west,font=\small,text=prediction] at (axis cs:2.62,.49) {$\bc/\rs=3\sqrt{3}/2$};
\end{axis}
\end{tikzpicture}
\caption{Capture and escape in T3. The dashed line is the prediction from Eq.~\eqref{eq:critical}. The later bisection samples overlap at this scale.}
\label{fig:capture}
\end{figure}

\subsection{How much does an escaping ray bend?}
\label{sec:angles}
For large $b/M$, the deflection angle has the expansion \cite[Eq.~(29)]{bodenner}
\begin{equation}
 \alpha(b)=4\frac{M}{b}+\frac{15\pi}{4}\left(\frac{M}{b}\right)^2
      +O\!\left(\left(\frac{M}{b}\right)^3\right).
 \label{eq:weakfield}
\end{equation}
Suppose my program returned exactly $4M/b$. At large $b/M$ its graph would almost coincide with the numerical curve in Fig.~\ref{fig:deflection}, even though it would miss the entire second term. How could I make that term visible?

In T2 I calculated $\alpha$ for $b/M=40,80,160,320,640$, with $D=10^4$ and $\epsilon=0.005$. I subtracted $4M/b$ from each angle. The residual should decrease approximately as the inverse square of $b/M$. A fit of $\log(\alpha-4M/b)$ against $\log(b/M)$ gave a slope of $-2.0311$ for all five points and $-2.00825$ for the last two. At larger impact parameters the slope is closer to $-2$, as one would expect when the higher powers of $M/b$ contribute less.

\begin{figure}[!htb]
\centering
\resizebox{.488\textwidth}{!}{\begin{tikzpicture}
\begin{loglogaxis}[paperaxis,width=.49\textwidth,height=2.05in,xlabel={$b/M$},ylabel={$\alpha$ (rad)},
 xtick={5.21,10,40,160,640},xticklabels={$5.21$,$10$,$40$,$160$,$640$},legend pos=north east]
\addplot[measured,thick,mark=*,mark size=1.45pt] table[x=bOverM,y=alpha] {figures/deflection.tex};
\addlegendentry{Numerical}
\addplot[prediction,dashed,thick] table[x=bOverM,y=leading] {figures/deflection.tex};
\addlegendentry{$4M/b$}
\end{loglogaxis}
\end{tikzpicture}}\hfill
\resizebox{.488\textwidth}{!}{\begin{tikzpicture}
\begin{loglogaxis}[paperaxis,width=.49\textwidth,height=2.05in,xlabel={$b/M$},ylabel={$\alpha-4M/b$ (rad)},
 xtick={40,80,160,320,640},xticklabels={$40$,$80$,$160$,$320$,$640$},legend pos=south west]
\addplot[measured,only marks,mark=*,mark size=1.8pt] table[x=bOverM,y=residual] {figures/residual.tex};
\addlegendentry{Residual}
\addplot[prediction,dashed,thick] table[x=bOverM,y=quadratic] {figures/residual.tex};
\addlegendentry{$(15\pi/4)(M/b)^2$}
\end{loglogaxis}
\end{tikzpicture}}
\caption{The left panel compares the calculated bending angle with its leading term. The right panel shows what remains after subtraction for the five largest impact parameters. Both axes in each panel are logarithmic.}
\label{fig:deflection}
\end{figure}

The slope tests the power of $M/b$. To test its coefficient, I put $x=M/b$ and divided the residual by $x^2$. By Eq.~\eqref{eq:weakfield},
\[
 R(x)=\frac{\alpha-4x}{x^2}=\frac{15\pi}{4}+O(x).
\]
The last two values were $R(1/320)\simeq11.91599144$ and $R(1/640)\simeq11.84807639$. The step from $1/320$ to $1/640$ has the same length as the step from $1/640$ to zero. Extending the line through those points one more step gives the intercept
\[
 2R(1/640)-R(1/320)\simeq11.78016.
\]
This estimate differs from $15\pi/4\simeq11.78097$ by about $0.0069\%$. This percentage measures agreement with the predicted coefficient. The $O(x)$ remainder alone gives no numerical error bound for the two-point extrapolation.

At the other end of the graph, $b/M=5.21$ is only slightly above $\bc/M=3\sqrt{3}\simeq5.196$. I obtained $\alpha\simeq5.535$ radians, over seven times the first-order prediction of $0.768$ radians. Adding back $\pi$ gives a total angular sweep of about $8.68$ radians, more than a full turn. This example helps explain how one ray can cross the disk plane several times. The logarithmic growth of the deflection as $b$ approaches $\bc$ from above is a theoretical result \cite[Eq.~(50)]{bozza}. I did not fit a logarithmic law to these points.

\subsection{Where in the image do the conserved quantities change?}
\label{sec:conservation}
In T4 I turned off the disk and used the camera from Fig.~\ref{fig:render}. At each sampled step I evaluated $\Co_n$ using the same $h_0^2$ as in the acceleration. To check angular momentum independently, I calculated $h_n=|\xvec_n\times\vvec_n|$ from the current position and velocity. For $h_0\ne0$ my two measures of drift were
\begin{equation}
 \delta_C=\max_n|\Co_n-\Co_0|,\qquad
 \delta_h=\max_n\frac{|h_n-h_0|}{h_0},\qquad
 \Co_n=\tfrac12|\vvec_n|^2-\frac{Mh_0^2}{|\xvec_n|^3}.
 \label{eq:drift}
\end{equation}
A check at the final point alone could miss a change that later reversed.

\begin{figure}[!htb]
\centering
\includegraphics[width=\textwidth,trim=0bp 0bp 0bp 35bp,clip]{F4-conservation.png}
\caption{Maximum sampled drift along each GPU ray. The left panel shows absolute drift in $\Co$, the right panel relative drift in $h$. Both panels include exhausted rays and use a logarithmic scale clipped to $[10^{-12},1]$. Compare the faint circle near the capture boundary with the spot at the center of the right panel.}
\label{fig:maps}
\end{figure}

Why should rays near the circular feature in Fig.~\ref{fig:maps} be sensitive to small changes? At $r=3M$ the circular solution is $u_*=1/(3M)$. If I write $u=u_*+\eta$ in Eq.~\eqref{eq:binet}, the constant terms cancel and
\[
 \eta''=\eta+3M\eta^2.
\]
For $|3M\eta|\ll1$, the linearized equation $\eta''=\eta$ has solutions $Ae^\phi+Be^{-\phi}$. A perturbation with $A\ne0$ has a growing component. The farther the ray sweeps around the black hole while the linear approximation holds, the more that component grows.

This calculation concerns nearby paths. The maps show how well two quantities are conserved along a computed path. They do not directly measure an error in direction. There is a further issue near the center of the angular-momentum map. Dividing by a very small $h_0$ can make even a small absolute change look large.

\subsection{Comparing the same rays on the CPU and GPU}
\label{sec:comparison}
I compared 14 launch states close to $\bc$, using $D=8\rs$ and an escape radius of $16\rs$. I rounded each initial position and velocity to Float32 before passing it to either integrator. Otherwise, near the capture threshold I might be comparing the effects of slightly different launch conditions.

I ran the CPU integrator twice for each launch. In one run I used the GPU step rule. In the finer Float64 run I used a fixed step of $0.0025$ and a limit of $40{,}000$ steps. Table~\ref{tab:gpu} compares the results. The finer run provides a numerical reference for this test.

\begin{table}[!htb]
\centering
\caption{Results for the 14 shared launch states. The outgoing-angle comparison uses only the rays that escaped.}
\label{tab:gpu}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lr@{}}
\toprule
Comparison or measurement & Result\\
\midrule
GPU outcomes agreeing with the finer CPU run & $14/14$\\
GPU outcomes agreeing with the CPU run using the GPU step rule & $13/14$\\
Largest outgoing-angle difference from the finer run & $1.134\times10^{-3}\ \mathrm{rad}$\\
Range of sampled GPU drift in $\Co$ (log-quantized) & $2.32\times10^{-7}$ to $3.12\times10^{-6}$\\
Reported fractional precision of shader \texttt{highp} & 23 bits\\
\bottomrule
\end{tabular}
\end{table}

The one disagreement occurred at the launch I had specified as critical. The CPU calculation using the GPU step rule ran out of steps. The GPU and the finer CPU calculation both classified the ray as captured. The rounded launch need not be exactly critical, and the exhausted run leaves the outcome undecided.

Even with agreement on all 14 classifications between the GPU and the finer calculation, one escaping ray stood out. At $b-\bc\simeq0.001\rs$ the outgoing angles differed by about $0.065^\circ$. For every other escaped ray the difference was less than $0.006^\circ$. The GPU probe stores the angle in 16 bits, with a spacing of $9.59\times10^{-5}$ radians, or about $0.0055^\circ$. The largest difference spans about 12 such intervals. The smaller differences are comparable to one interval or less.

The drift values in Table~\ref{tab:gpu} give me no bound on the error in the outgoing angle. To check that angle I had to compare the directions themselves. I did not record the hardware or driver details for this browser test.

\subsection{What happens when I halve the step scale?}
\label{sec:convergence}
For T5 I returned to the CPU integrator and fixed $b=4\rs$ and $D=100\rs$. If the angular error varies as $\epsilon^4$, halving $\epsilon$ should reduce the error by a factor of 16. I halved $\epsilon$ four times, from $0.08$ to $0.005$, and compared each angle with a Float64 reference computed at $\epsilon=0.0005$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}
\begin{loglogaxis}[paperaxis,width=.76\textwidth,height=2.1in,xlabel={Step scale $\epsilon$},
 ylabel={Angular error (rad)},xtick={.005,.01,.02,.04,.08},
 xticklabels={$0.005$,$0.01$,$0.02$,$0.04$,$0.08$},legend pos=north west]
\addplot[measured,only marks,mark=*,mark size=2pt] table[x=eps,y=error] {figures/convergence.tex};
\addlegendentry{Measured}
\addplot[prediction,dashed,thick] table[x=eps,y=order4] {figures/convergence.tex};
\addlegendentry{Slope $4$}
\end{loglogaxis}
\end{tikzpicture}
\caption{Convergence for the single scattering orbit at $b=4\rs$. The dashed line passes through the error at $\epsilon=0.08$ and decreases by a factor of 16 at each halving. The fitted slope of the five measured points is $3.982$.}
\label{fig:convergence}
\end{figure}

A least-squares fit on the logarithmic axes in Fig.~\ref{fig:convergence} gave a slope of $3.981998$. How much did the reference itself affect the result? Halving its step scale to $0.00025$ gave a slope of $3.979959$. Both fits are close to four for this orbit.

The angular error decreased from $1.37\times10^{-7}$ to $2.19\times10^{-12}$ radians while the number of steps rose from 218 to 2696. For one ray I can afford the extra steps. In the image I have to repeat the calculation for every pixel. This test leaves open how accurately a ray close to $\bc$ can be traced within 400 GPU steps.

\section{What I can read from the image}
\label{sec:image}
I started by asking how a flat disk could appear to wrap around the shadow. It helps to consider what a single pixel tells me. Its position on the screen gives the direction of the ray at the camera. The light added to that pixel depends on where the ray meets the disk after it bends. A ray that starts out above the shadow in Fig.~\ref{fig:render} can bend around the black hole and reach the far side of the disk.

There is a simple way to see why the program checks for more than one crossing. The plane of a nonradial ray from my inclined camera and the disk plane both contain the center of the black hole. They intersect in a line through the center. Each time the angle in the ray's plane advances by $\pi$ after a crossing, the ray reaches that line again, provided the path continues that far. Whether the crossing adds light depends on its radius. With the settings in Fig.~\ref{fig:render}, a crossing at $2.5\rs$ would lie inside the disk's inner edge and contribute no light. A crossing at $4\rs$ would fall on the disk.

The large angular sweep in Section~\ref{sec:angles} shows how higher-order images can arise. To identify individual photon subrings I would need to distinguish rays by the number of half-orbits between emission and observation \cite{johnson}. I did not record those counts for Fig.~\ref{fig:render}. The narrow arc alone does not tell me which orders, if any, I have resolved.

The dark region also needs some care. The horizon is at $2M$, while the capture threshold for incoming rays from infinity is an impact parameter of $3\sqrt{3}M$. They measure different things. To predict a radius in pixels for a camera at $9\rs$ I would have to relate the local viewing angle to the impact parameter and then to the screen coordinates. My camera uses Euclidean directions in place of a local relativistic frame. Also, an exhausted ray receives no starfield light and can look dark even though its final outcome is unknown.

The relative difference of approximately $10^{-13}$ in T3 was obtained for the capture threshold using the separate CPU integrator, not for every ray in the interactive image. Some near-critical rays in the GPU renderer may require more than 400 steps before their outcome can be determined.

Finally, the temperature profile, texture, and exposure affect the difference in brightness across the disk along with the frequency shifts in Section~\ref{sec:light}. I use these choices to visualize the disk. Calculating a physical spectrum would require a model for the emitted flux, such as that of Page and Thorne \cite[Eqs.~(11b)--(12)]{page}, and a treatment of radiative transfer. I have restricted the calculation to a nonrotating black hole and to the spatial paths of photons.

\section{Conclusion}
The Cartesian equation let me trace each ray in its own plane and check all the intersections against the same flat disk. The separate CPU calculation reproduced the capture threshold to a relative difference of about $10^{-13}$. It gave $11.78016$ for the second-order deflection coefficient, compared with $15\pi/4\simeq11.78097$, and a fitted convergence order of $3.982$ for the orbit at $b=4\rs$.

What do these tests tell me about the image? For the 14 launches near the capture threshold, the GPU agreed with the finer CPU run on every outcome. Yet for one escaping ray the two outgoing angles differed by $0.065^\circ$. To find out how much such differences matter for the narrow arc in Fig.~\ref{fig:render}, I would select pixels along it and record the radius and angular sweep at each disk crossing. Repeating the traces with smaller steps would let me check whether the same parts of the disk continue to contribute to those pixels.

A further direction is to extend the ray tracer to rotating (Kerr) black holes and investigate how black hole spin affects photon trajectories, capture boundaries, and the resulting images.

\section*{Code and data}
\addcontentsline{toc}{section}{Code and data}
The \href{https://github.com/MindqueBlast/black-hole-raytracer}{project repository} contains the source code. In the \href{https://black-hole-raytracer.vercel.app}{interactive simulator} I included diagnostic views of $\Co$ and $h$ and options to export the image as a PNG and its settings as a JSON file. The command for the CPU experiments, run from the repository root, is \href{https://github.com/MindqueBlast/black-hole-raytracer/blob/main/scripts/run-validation.js}{\texttt{node scripts/run-validation.js}}. The \href{https://github.com/MindqueBlast/black-hole-raytracer/tree/main/docs/research-results}{research-results directory} contains the numerical and browser results, refinement checks, and image settings.

The \LaTeX{} source includes the images in Figs.~\ref{fig:render} and~\ref{fig:maps} and the data used for the plots. The file \texttt{capture.tex} gives the trials in Fig.~\ref{fig:capture}. The files \texttt{deflection.tex} and \texttt{residual.tex} give the two panels of Fig.~\ref{fig:deflection}, and \texttt{convergence.tex} gives the errors and reference line in Fig.~\ref{fig:convergence}.

\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
I thank my mentor, Yaashaa Golovanov, for helping me understand the mathematics necessary for this project. During this phase, I was also assisted by AI. Initially, this project was merely a simulation, but he (Yaashaa Golovanov) persuaded me to undertake the necessary mathematical learning and develop a coherent scientific understanding of what had begun as a playful activity.

I am also grateful to him for connecting me with Dr.\ Deepika Bollimpalli, an astrophysicist at the Indian Institute of Technology Indore, who conducted an oral examination of this project and provided guidance on future research directions. This is a course of learning and research that I am now actively pursuing.

Other than assistance in learning the mathematical machinery, I did not use AI in any other part of the work. Therefore, everything presented here is my own work. 

\end{document}